\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.04in,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfauthor={Donald D. Poindexter, Jr.}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A sharper competitive bound for splay trees}
\author{Donald D. Poindexter, Jr.\\[3pt]\normalsize Stanford University}
\date{19 December 2026\\[3pt]\small January 2027 revision of
\href{https://doi.org/10.5281/zenodo.25649948}{Zenodo v1.0}}
\newcommand{\license}{\par\smallskip\noindent{\footnotesize
\copyright\ 2026 Donald D. Poindexter, Jr.\quad
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}
\hypersetup{pdftitle={A sharper competitive bound for splay trees}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Ok}{O_{\kappa}}
\begin{document}
\maketitle
\begin{abstract}
We prove that ordinary bottom-up Splay serves every successful search
sequence on \(n\) keys at cost
\(O((n+\OPT)\log\log n\,\log\log\log n)\), with logarithms bounded
below by one. Here \(\OPT\) pays for requests and arbitrary rotations
and serves each requested key at the root. We use the ordered pairing
process of Chmel et al. For values in \([1,B]\), we bound the number of
pairs by \(O(I\log B+V)\), where \(I\) counts insertions and \(V\) counts
unit value changes. The key is to record the gap at entry and bound its
later error separately at each pass count. We also give a comparator
theorem with shallow rotations, bounded proper straight runs and
\(O(\log^2 n)\) height. This height suffices because the pairing process
uses a logarithmic function of depth.
\end{abstract}

\section{The bound and its ingredients}

In a binary search tree (BST) a rotation promotes a child over its parent.
An offline execution chooses its initial tree, rotates anywhere at unit
cost and pays one unit to serve a request when its key is the root.
There is no prescribed final tree. Write \(\OPT(X)\) for the minimum cost
on the given dictionary. Sleator and Tarjan's Splay~\cite{st} starts from a specified
tree \(T\). It promotes the target by a zig when only a parent remains.
With two ancestors it promotes the parent and then the target if the
edges agree in direction (zig-zig), and the target twice otherwise
(zig-zag). It repeats until the target is the root. Its cost \(S_T(X)\)
counts rotations plus requests, equivalently the sum of search path
lengths in vertices. All logs are binary. Put
\(L_1=\max\{1,\log n\}\) and \(L_{i+1}=\max\{1,\log L_i\}\).

\begin{theorem}\label{thm:main}
There is an absolute constant \(C\) such that, for every \(n\ge1\),
every initial \(n\)-key BST \(T\) and every finite word \(X\) on its keys,
\[
                S_T(X)\le C\,(n+\OPT(X))\,L_2 L_3 .
\]
\end{theorem}

Chmel et al.~\cite[Theorem 1]{chmel} obtain the factor \(L_2 L_3^2\).
The December 2026 statement of \texttt{Results.splay\_refined} in the Lean project~\cite{lean} gives the factor
\(L_2 L_3 E(24 L_2)\), up to conventions for small arguments and
rounding. Here \(E(G)=2^{40(d+1)}((d+1)!)^4\), with \(d\) the number
of iterated ceiling logarithms needed to reach at most two from \(G\).
Theorem~\ref{thm:main} removes the unbounded factor \(E\) in this
comparison. The proof below is a mathematical argument using the
framework of the preprint. The algorithm is unchanged. A constant
competitive ratio remains open.

\paragraph{Related work.}
Peng and Wu~\cite{pw} also study adjacent pairings. They charge arbitrary
label resets and give a Splay bound sensitive to depth drift in a normal
comparator. Here the pairing estimate charges the total unit variation,
so one large change can cost many units. Theorem~\ref{thm:main} requires
no extra drift hypothesis.

\paragraph{Where the saving comes from.}
In the analysis of Chmel et al., a straight double rotation gives two
comparisons among children of a common path. Comparisons within an
interval form passes of disjoint adjacent pairs. The cost of changing the
values used by these passes is potentially much larger than the cost
of inserting new elements. Lemma 26 of~\cite{chmel} bounds the number
of pairs by \(O(IB+V\log B)\) for value cap \(B\). Our main saving
is to give \(V\) a constant coefficient. Section~\ref{sec:pairs} proves
the bound \(O(I\log^2 B+V)\) that suffices for Splay and then improves
its first term by replaying the same comparisons on a smaller range.

There is a separate issue of representing the offline execution.
Section~\ref{sec:comp} proves Theorem~\ref{thm:comp} directly. Allowing
a second logarithm in the height lets us use unweighted stacks. We pay
for every rotation between successive representations.
Section~\ref{sec:physical} gives the transfer from actual splays to
the ordered process, including the choices of order and the counts at
initialization. Section~\ref{sec:end} combines the estimates.

\section{Ordered pairing passes}\label{sec:pairs}

We state the process of~\cite[Section 5.5.1]{chmel} with explicit
parameters. Fix integers \(B\ge2,\ b\ge1,\ e\ge0\) and a real
\(0<\gamma\le1/2\). A finite set of elements has integral values
\(f\in[1,B]\), initially arbitrary. There are initially no blocks.
Each element belongs to at most one block. A block has a creator,
an ordered list of members and a pass count. The creator need not
belong to the block. The following operations are allowed.
\begin{itemize}
\item Create an empty growing block of count zero. Each creator may
have at most \(b\) growing blocks at a time. Convert a growing block to
shrinking.
\item Insert an unassigned element at the left end of a growing block
if its value strictly exceeds the creator's. Delete a member of a
shrinking block. Split a shrinking block into consecutive shrinking
pieces inheriting the count and creator, retiring the original.
\item Change a value by one unit within the range.
\item In a pass on a shrinking block choose disjoint adjacent pairs.
In each pair the strictly smaller element wins and stays. The loser
goes to the left end of a growing block created by the winner. If the
pre-pass count exceeds \(e\), the number of pairs must be at least
\(\gamma\) times the pre-pass size. Increment the count.
\end{itemize}
All comparisons of a pass use the values at its start. Let \(I\) count
direct insertions, \(V\) unit changes and \(A\) individual pairs.
A move upon losing contributes to \(A\) only.

\begin{theorem}\label{thm:pairs}
Every finite legal trace satisfies \(A=O(I\log B+V)\), with a constant
depending only on \(b,e,\gamma\).
\end{theorem}

We first prove a weaker estimate. Our proof uses the decay and
order arguments of~\cite[Lemmas 26--27]{chmel}. The use of the previous
loss of the present winner, and cancellation over consecutive losses,
has precedents in the analysis of self-adjusting heaps by Sinnamon
and Tarjan~\cite[Sections 4--5 and 7]{sinnamon} and by Tarjan and
Xu~\cite[Section 7]{xu}. Here the values can change even between two
joins to the same block. We need to control the resulting error without
paying for every pass count separately.

\subsection{Errors at a fixed pass count}

A \emph{membership} begins at a direct insertion or a loss. It persists
through wins, conversions and splits and ends at a loss, deletion or
the end of the trace. There are \(N=I+A\) memberships. A \emph{history}
runs from a direct insertion through consecutive memberships of its
element until deletion or the end. There are \(I\) histories.

The age of a pair is the pre-pass count. Write \(n_j\) for the number
of pairs of age \(j\), \(c=e+1\), and \(\rho=1-\gamma\). Then
\begin{equation}\label{eq:age}
 n_j\le N\rho^{\max(0,j-c)},\qquad
 \sum_{j\ge0}\sqrt{n_j}=O(\sqrt N).
\end{equation}
Indeed, follow the members of a growing block from its conversion.
A split partitions the survivors and no one joins the shrinking pieces.
A member reaches at most one pass of a given age in this membership.
From age \(c\) onward at most a fraction \(\rho\) of those reaching one
age can reach the next. Sum over the original growing blocks and then
sum the geometric series of square roots.

At the start of a membership of \(z\) in a block created by \(u\), store
the positive integer \(x_z=f(z)-f(u)\). Keep this record fixed until
the membership ends. For a pair \(p\) let \(s,d\) be the old records of
the loser and winner respectively, and \(r\) the new record of the loser.
Define the signed error \(\eta_p\) by
\begin{equation}\label{eq:err}
                         r=s-d+\eta_p .
\end{equation}
The three records in this equation are sampled at different joins.

\begin{lemma}\label{lem:err}
For every \(j\), \(\sum_{p:\,\mathrm{age}(p)=j}|\eta_p|\le (1+b)V\).
Consequently
\[
 \sum_p \sqrt{|\eta_p|}=O(\sqrt{NV}),\qquad
 \sum_p \log^i(1+|\eta_p|)=O(\sqrt{NV})\quad (i=1,2).
\]
\end{lemma}
\begin{proof}
Subtract the two stored gaps from the actual comparison as in
\eqref{eq:err}. The error is the loser's value change since joining,
minus the winner's change since joining, plus the creator's value at
the loser's join minus its value at the winner's join. A change of a
participant can be used at most once at this age in its membership.

For a fixed growing block draw the time interval between the two joins
of each pair of age \(j\) from that block. These intervals have disjoint
interiors. Before conversion the block was filled in reverse time order.
After conversion, the surviving lists are order-preserving subsequences.
Two passes at the same age occur in distinct pieces separated by a
split, or are the same pass. In the latter case the pairs are disjoint
and adjacent. Thus the two join ranges are separated in either case.
Each range lies within the growing phase of its original block. At
most \(b\) such ranges for one creator can cover a unit change. This
also bounds the use of variation of any other record of the creator
sampled consistently at the joins.

This proves the fixed-age bound. Cauchy--Schwarz at each age gives
\[
 \sum_p\sqrt{|\eta_p|}\le\sqrt{(1+b)V}\sum_j\sqrt{n_j}.
\]
Apply~\eqref{eq:age} and \(\log^i(1+t)=O(\sqrt t)\) for \(t\ge0\).
\end{proof}

\subsection{A record of the preceding winner}

\begin{lemma}\label{lem:weak}
With the same parameters, \(A=O(I\log^2 B+V)\).
\end{lemma}
\begin{proof}
Set \(L_z=\log x_z\) during a membership and zero outside one.
Let \(D\) be the sum over elements of the total absolute variation of
\(L_z^2\). Since each record starts at zero and stays nonnegative, its
variation is at most twice its positive variation. A direct insertion
adds at most \(\log^2 B\). On a loss, \(r\le s+|\eta_p|\).
The derivative of \(\log^2 t\) is \(O(1/\sqrt t)\) on \(t\ge1\).
Integrating over an increase and applying Lemma~\ref{lem:err} gives
\begin{equation}\label{eq:D}
                         D=O(I\log^2 B+\sqrt{NV}).
\end{equation}

Give each element \(w\) a second record \(\lambda_w\), zero at direct
insertion. Whenever \(w\) loses, replace \(\lambda_w\) by the current
\(L\) of its winner. Leave it unchanged on a win. Let \(\Delta_h\)
denote the signed increment at a pair \(h\). Telescoping on each history
gives \(\sum_h\Delta_h\le I\log B\).

Suppose \(v\) beats \(w\) at \(h\) and both memberships began by losses.
Their common creator \(u\) beat \(v\) at some pair \(p\) and \(w\) at
some pair \(q\). Use \(s,d,r\) from~\eqref{eq:err} at \(p\). Let \(a\)
be the record \(x_u\) at \(q\). The two samples \(a,d\) of \(u\) can
belong to different histories. We have \(\Delta_h=\log r-\log a\).
By the arithmetic--geometric mean inequality,
\begin{align}
 2 &\le 2\log(r+d)-\log r-\log d \notag\\
   &=\Delta_h+(\log a-\log d)+2(\log s-\log r)
                         +2\log(1+\eta_p/s) \notag\\
   &\le\Delta_h+|\log a-\log d|+2|\log s-\log r|
                         +2\log(1+|\eta_p|). \label{eq:signed}
\end{align}
If either membership began by direct insertion use instead
\(2\le\Delta_h+2+\log B\).

Write \(F_h\) for everything after \(\Delta_h\) in the applicable
upper bound. For each fixed age \(j\) of \(h\) we claim
\[
       \sum_{h:\,\mathrm{age}(h)=j} F_h^2
                         =O(I\log^2 B+\sqrt{NV}).
\]
For nonnegative \(z,t\), \((z-t)^2\le |z^2-t^2|\).
The first difference in~\eqref{eq:signed} therefore costs at most
\(bD\) in squared sum by the creator argument of Lemma~\ref{lem:err}.
The second costs at most \(4D\), since \(p\) begins the current
membership of \(v\) and that membership can participate only once at
age \(j\). The same uniqueness and Lemma~\ref{lem:err} bound the
squared sum of the last term by \(O(\sqrt{NV})\). At most \(I\)
exceptional pairs touch direct-insertion memberships at this age.
The claim follows by~\eqref{eq:D} and the sum-of-squares inequality.

Cauchy--Schwarz at each age and~\eqref{eq:age} now yield
\[
  2A\le I\log B+O\bigl(\sqrt{NI}\log B+N^{3/4}V^{1/4}\bigr).
\]
By Young's inequality the last two terms, including their constants,
are at most \(N/2+O(I\log^2 B+V)\). Use \(N=I+A\) and absorb.
\end{proof}

\subsection{Replaying the comparisons}

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
Use the same structural operations, pass counts, pairs and winners.
Discard the original unit changes. In the new trace the intended label
is \(2+\floor{\log x_z}\) on a membership and 1 when unassigned.
Use cap \(B'=3+\floor{\log B}\). At direct insertion raise the entrant
to one above its creator, insert, then set the intended label. They
are distinct by original legality. Reset a deleted element to 1.
Implement all adjustments by unit changes.

Before a pass, if the intended winner's label is at least the loser's,
lower it to one below the loser's. This is possible since the loser has
label at least 2. Pairs are disjoint. Do the pass, restore the winners
and set the losers' new labels. These temporary changes impose no
other comparisons. In particular a growing block places a restriction
on a direct insertion only at the time of that insertion.

The permanent increases at insertion cost \(O(I\log B)\). A permanent
increase at a loss needs \(\eta_p>0\) and costs at most
\(1+\log(1+\eta_p)\). Permanent decreases are paid for by increases.
For a temporary lowering when \(\eta_p\le0\), we have \(d<s\) and
\(\floor{\log d}\ge\floor{\log s}\), so the bins agree. Lowering
costs one and \(d>s/2\), hence \(r<s/2\). The loser's permanent drop
pays for lowering and restoration up to a factor two. When \(\eta_p>0\),
we have \(d<s+\eta_p\), so the lowering costs at most
\(2+\log(1+\eta_p)\). As positive errors are integral, the total
number of changes in this trace satisfies
\[
                 V'=O\left(I\log B+\sum_p\log(1+|\eta_p|)\right).
\]
Apply Lemma~\ref{lem:weak} once to this trace. Since
\(\log^2 B'=O(\log B)\), Lemma~\ref{lem:err} gives
\(A=O(I\log B+\sqrt{NV})\). Absorb a small multiple of \(N=I+A\)
as before.
\end{proof}

\section{A relaxed comparator theorem}\label{sec:comp}

Depth and height count edges. A \emph{rib} is a maximal path of
consecutive left edges or consecutive right edges. It is proper if
it does not start at the root. Maximality is in the whole tree, so
a proper rib starts after a turn. A suffix of a straight root spine
does not qualify. Call a rotation \emph{shallow} if the
promoted key has depth one or two just before the rotation.

\begin{theorem}[Relaxed comparator]\label{thm:comp}
Let \(n\ge2\). Suppose a BST execution serves \(m\) requests at the root
using \(r\) arbitrary rotations. There is a sequence of BSTs
\(Q_0,\ldots,Q_\ell\) on the same keys, with its own initial tree, such
that
\begin{enumerate}
\item \(\ell=O(n+m+r)\), and each transition is one shallow rotation,
\item at strictly increasing indices \(1\le t_1<\cdots<t_m\le\ell\)
the roots are the requested keys in order, and
\item every tree, including the initial tree and every intermediate
tree, has height \(O(\log^2(n+1))\) and proper ribs of at most 54 edges.
\end{enumerate}
All constants are absolute.
\end{theorem}

Theorem 2 of~\cite{chmel} asks for logarithmic height. For this
application we can relax the height requirement and prove the
comparison directly. We use the unweighted stack idea of
Bose et al.~\cite[Section 2]{bose} and the idea of folding a path
from the two ends, as in Brodal and Rysgaard~\cite[Section 4]{br}.
We give the endpoint update argument for the particular stacks we
use. No stack is maintained by the online Splay algorithm.

\subsection{Paying for changes near the root}

A \emph{top} is a nonempty ancestor-closed key set. A replacement
rearranges its keys and keeps the hanging subtrees intact in their
inorder gaps. In particular, the top contains the root.

\begin{lemma}\label{lem:bridge}
The requested roots can be realized by one top replacement per request
with total top size at most \(m+r\).
\end{lemma}
\begin{proof}
Let \(\mathcal I(T)\) be the set of the \(n\) key intervals of rooted
subtrees of \(T\), including the whole interval. Ignore the identity
of the root of each interval. Use the potential
\(d(A,W)=|\mathcal I(A)\setminus\mathcal I(W)|\), where \(A\) is the
tree we build and \(W\) the given execution. Start them equal.
A rotation of \(W\) exchanges just one interval, so raises the
potential by at most one.

When \(W\) serves \(x\), remove from both trees the subtrees on all
inclusion-maximal common proper intervals. These intervals are
disjoint and none contains \(x\). The remaining keys form the same
top \(P\) in each tree. Two removed subtrees are separated by their
lowest common ancestor in \(P\), hence occupy distinct gaps. Replace
the shape on \(P\) in \(A\) by that in \(W\) and reattach the old
subtrees of \(A\). This serves \(x\). The intervals inside the removed
subtrees keep their previous status. Of the \(|P|\) intervals rooted
in \(P\), previously only the whole interval agreed, by maximality.
Now all agree. The drop is exactly \(|P|-1\). Sum over the requests.
\end{proof}

We use the restricted-rotation lemma of Chmel et al.%
~\cite[Lemma 39]{chmel} on the tree of top keys alone. A replacement
on \(k\) keys takes at most \(4(k-1)\) shallow rotations. If proper ribs
in the two skeletons have length at most \(D\), the intermediate
skeletons have proper ribs of length at most \(D+1\).

For completeness, reduce each skeleton to the increasing right path.
First promote the root's right child until the maximum is the root.
Thereafter, while the root has a left child \(v\), promote the right
child of \(v\) if present, and otherwise promote \(v\). In the second
stage the right spine below the root has no left subtrees. Promoting
\(v\) extends this clean part by one. Each promotion of a right child
adds a distinct key to the left spine below the root. Keys once on
either spine stay on a spine, counting the root as on both.
Thus each kind of promotion occurs at most \(k-1\) times. Reverse the
second skeleton's reduction to finish.

For the rib bound, promoting \(v\) with no right child changes only
spines. In a right-child promotion the transferred middle subtree
changes from a left subtree of the promoted key to a right subtree
of its old parent. This can extend a proper right run by one edge.
Its new first edge leaves the left spine. Such a run can subsequently
only shorten, since the algorithm removes its first edge when it
promotes that child, and never adds above that run while it is there.
No other proper run grows. This gives the bound in both reductions.

Filling each gap
throughout preserves depths of skeleton keys and lifts every rotation.
Height is at most \(k\) plus the maximum hanging height, taken as zero
if there are no hanging trees. If both full endpoints have \emph{all}
straight runs of length at most \(D\), intermediate proper ribs have
length at most \(2D+2\). Indeed, a proper skeleton run can be followed
by one exit edge and at most \(D\) further edges. A skeleton spine
starting at the global root is still exempt.

Thus Lemma~\ref{lem:bridge} gives at most \(4r\) shallow rotations.
We next encode this sequence twice. Put \(H=1+\ceil{\log(n+1)}\).
In each encoding a stable representation preserves the original root.
For every shallow input rotation we exhibit a common top of the two
representations of size \(O(H^2)\). Its size summed over the input
sequence is linear in \(n\) plus the sequence length. We apply the
restricted-rotation lemma after \emph{each} encoding.

\paragraph{Accounting for temporary forests.}
To compare two representations we may first separate a component
at a top and later join components by a top, setting aside individual
keys as needed. Include all keys on the path from the component root to
any edited region. The union of the exposed keys is a top in both
endpoint trees if it includes their roots. Indeed, moving forward one
can first enter an untouched subtree only at its root. Apply the same
argument backwards. The untouched subtrees stay whole and their gaps
are determined by order. Thus the sum of exposure sizes bounds the
common top size. Only the resulting rotations between endpoint trees
are executed.

\subsection{Stack digits and the first encoding}

Consider a stack of sorted keys updated at the minimum. Reflect the
construction for updates at the maximum. At successive levels
\(i=0,\ldots,h\), store \(d_i\in\{1,2,3\}\) units of \(2^i\) keys each.
There are no levels in an empty stack. A unit consists in order of a
perfect tree on \(2^i-1\) keys followed by a separator. In the ordinary
representation the separators form an increasing right path, each with
its perfect tree on the left. Height is \(O(H)\) and the first key is
at the root.

Push a new unit at the front of level zero. At four units merge the
last two into the first unit of the next level. In symbols the two
units \(U,a,V,b\) become the perfect tree with root \(a\) and children
\(U,V\), followed by \(b\). Two units remain at the lower level.
For a pop remove the first level-zero unit. At an empty level with a
higher level, split the first higher unit by the inverse rule.
Propagate carries or borrows as needed and omit an empty highest level.

If \(j\) is the highest level reached by one update, then over \(q\)
updates to any collection of stacks starting empty,
\begin{equation}\label{eq:digits}
 \sum_{\text{updates}}(1+j)^2
  =\sum_{i\ge0}(2i+1)\,\#\{\text{updates reaching }i\}
  \le \sum_{i\ge0}(2i+1)q\,2^{-i}=6q .
\end{equation}
Indeed a change passed to the next level leaves the current digit at
two. Passing another needs at least two more changes. The first pass
from absence also needs at least two, and disappearance of a highest
digit passes nothing. Induct over levels. Always \(j=O(H)\).
In the ordinary stack one elementary merge or split at level \(i\)
exposes \(O(i+1)\) keys, using the path through the affected levels
and the separating pivot. Thus \(O((1+j)^2)\) suffices for an update.

\paragraph{Bounding height.}
Leave the global root separate. In each child subtree follow a chain
from its root, continuing to a child precisely when that child's
subtree has strictly more than half the current size. Encode a chain
with its last key \(z\) at the root. The smaller ancestors of \(z\)
increase down the chain. Store them in the left stack, updated at its
minimum. The larger ancestors decrease and go in the right stack,
updated at its maximum. Encode off-chain trees recursively. A smaller
ancestor contributes its left subtree in the gap immediately before its
key, a larger ancestor its right subtree immediately after. The two
remaining gaps at \(z\) receive its children. Each chain costs \(O(H)\)
in depth and each move to another chain at least halves subtree size.
The stable height is \(O(H^2)\).

To separate the original root \(v\) of such a component, if \(v=z\)
detach its two children. Otherwise pop \(v\) from its stack, exposing
\(z\) as well. Detach the outward gap as the light child. This leaves
exactly the encoding of the continuing child, since all sizes within it
are unchanged. The former gap after a removed minimum becomes the new
first gap, also when the stack empties. A maximum pop is symmetric.
The reverse operation joins a key and two encoded children, using one
push if there is a continuing child.

A shallow rotation rearranges a top of at most three keys on the path
to the promoted key. Remove the separate root, strip the remaining
top keys from above and rejoin from below in their new order. Leave
the new root separate. This uses constantly many stack updates and
extra exposures. A continuing suffix retains both stacks and all their
digit states. Only empty stacks are discarded. Bottom-up initialization
uses at most \(n\) pushes. Equation~\eqref{eq:digits} and the common
top argument give total size \(O(n+r)\) and maximum size \(O(H^2)\).
The first lift therefore gives \(O(n+r)\) shallow rotations through
trees of height \(O(H^2)\).

\subsection{Folding a stack}

For the second encoding keep the same digit rules and change the
stable shape. Consider an increasing path with subtrees in the gaps
immediately before its keys and empty gap after its maximum. Form
a new path by repeatedly taking either the least or the greatest
remaining key. Continue right from a least key and left from a greatest
key. Fill the gaps in order. Reflect this rule for a decreasing path.

For the separator path take a whole lowest remaining level in increasing
order, then a whole highest remaining level in decreasing order, and
alternate until exhausted. For example, with five levels the order of
groups is \(0,4,1,3,2\). Within each nonempty perfect tree fold the
descending leftmost path, including its root, in groups of one key,
starting with the largest. Recurse on the right subtrees hanging from
this path, now folding ascending paths starting with the smallest.
Alternate orientations at each recursion.

\begin{lemma}\label{lem:fold}
In the folded stack every straight run on stack keys has length at
most eight. An update reaching level \(j\) exposes \(O((1+j)^2)\)
keys in a common top, counting the inserted or removed extreme as well.
\end{lemma}
\begin{proof}
Within one path component there are at most three consecutive edges
of the same direction, by the group sizes. Starting at its root in
the original direction, a straight path reaches the far extreme in at
most three edges and stops at the empty outward gap. In the other
direction it can enter only the off-path tree of the first key,
then take at most three edges in that component's original direction.
This includes singleton components. A general straight run uses at most
three internal edges, one first exit and at most four further edges.

Consider first the perfect trees in a merge \(U,a,V,b\). In each of
\(U,V\) expose the union of the original leftmost and rightmost paths.
In either orientation this is a connected top of its folded tree.
One path is the initial component and the other, apart from the root,
is the component starting at the root's opposite child. Off this union
the folds are identical in the two orientations. Branches off the left
path start with a right fold and those off the right path with a left
fold. In the merged perfect tree the first left fold contains \(a\)
and the leftmost path of \(U\). The other path in \(U\) starts a right
fold. The tree \(V\) starts with a right fold and its root's left
offshoot starts with a left fold. Hence the same exposed keys together
with \(a,b\) suffice on both sides of the merge. This costs \(O(i+1)\)
keys for level \(i\) and also proves the inverse split.

It remains to reach the edited units from the root. During a carry or
borrow let a temporary digit of four form one group, and let an empty
digit retain its turn until the update finishes. These are comparison
snapshots only. For an elementary change through level \(t\), expose
the first \(t+1\) low and \(t+1\) high groups in pairs, or stop at
exhaustion. Take \(t=0\) for the initial edit and \(t=i+1\) for a
merge or split. This prefix costs at most \(8(t+1)\) separators.
If the highest index changes, expose the entire separator path, still
of size \(O(t+1)\).

Otherwise the unpeeled middle has identical order and gap contents.
Indeed a merge ends at the same separator \(b\) as its two inputs,
so the last low boundary is unchanged, also for a split into an empty
digit. A removal emptying level zero removes the minimum with empty
preceding gap. No surviving stack key moves across the cut. Insertion
reverses this. Perfect trees at unchanged separators remain whole.
Add the extreme paths just described for the changed units, and sum
\(O(t+1)\) over the cascade. The common top argument gives the claim.
\end{proof}

\subsection{The second encoding and service times}

\begin{proof}[Proof of Theorem~\ref{thm:comp}]
Use every rotation of the first lift. Leave the current root separate.
Group other keys into maximal chains of like incoming direction,
including the two chains off the root. Encode each descending chain by
a folded maximum stack and each ascending chain by a folded minimum
stack. Attach the recursively encoded off-chain trees in the order gaps.

Put \(D=8\). In a stack the depth of the \(i\)-th smallest key is at
most \((D+1)i\). There are at most \(i-1\) right turns and at most
\(i\) left runs. Reflect for the other end. The off-chain tree of the
\(i\)-th original key lies between it and its predecessor along the
chain, or in the outer gap for \(i=1\). Its attachment is at one of
these neighbors. A search crossing \(i\) original chain keys thus pays
\(O(i)\) depth including the exit. This preserves height \(O(H^2)\).

A left run can cross at most two stack boundaries. After the first exit
it starts at a stack root. At the minimum of a descending stack the
left gap is empty. At the minimum of an ascending stack a nonempty
left gap leads to a descending stack, where the run ends. Reflect for
right runs. This argument includes the separate root and gives the
stable bound \(D_0=3D+2=26\) on all straight runs.

For one input rotation take the path to the promoted key and include
also the root of the middle subtree transferred between the pivots,
if present. These at most four keys form a top at both endpoints.
Including the middle root ensures that every key outside the top keeps
its incoming direction. Strip the top keys from above. After removing
the separate root each removal is a pop at the original top of a
chain. Keep detached children with their original incoming directions.
The continuing chain retains its suffix and digit state. Reattach
in reverse construction order with the new directions and leave the
new root separate. There are at most eight endpoint edits.

For example, popping the minimum of an ascending chain detaches the
gap before it and makes the next gap the new outer gap. Exposing the
extreme and its path costs at most \(D+1\) stack keys in a stable
stack. All unaffected gap trees remain intact. Thus Lemma~\ref{lem:fold}
applies also with the off-chain trees present. Initialize by at most
\(n\) pushes from empty. By~\eqref{eq:digits} the sum of top sizes
is \(O(n+r)\), with maximum \(O(H^2)\). In the second lift, intermediate
height is therefore \(O(H^2)\) and every proper rib has length at most
\(2D_0+2=54\).

Both representations preserve the root at stable endpoints. Keep the
original service markers at these endpoints. If a marker would be at
index zero or coincide with the preceding marker, insert a root-child
rotation and its inverse before serving. This costs at most \(2m\)
rotations. The detour is on two top keys with stable fringes, so the
same run bound holds and height increases by at most one.
\end{proof}

\section{From splays to passes}\label{sec:physical}

We give the accounting from Section 5 of Chmel et al.~\cite{chmel}
in the form needed here. We use their heavy paths, lazy intervals
and local description of a splay. We make the choices of order and
the initialization costs explicit. Section~\ref{sec:pairs} replaces
their analysis of the abstract process.

Before request \(x_i\) advance the comparator of Theorem~\ref{thm:comp}
to \(Q_{t_i}\), then hold it fixed throughout the splay. Put
\[
 M=n+m+\ell,\qquad
 G=\max_{0\le j\le\ell}\ceil{1+\log(2+\operatorname{height}(Q_j))}.
\]
Height is measured before adding null leaves. We use the shallow
rotations and the rib bound here and keep \(G\) symbolic. For
\(n\ge2\) we have \(G\ge3\).

\subsection{Paths, intervals and the counts}

Number the keys in order and write \(\bot_i\) for the null in the gap
after \(i\) keys. In the Splay tree give each internal vertex a middle
leaf carrying its key, keeping the left and right subtrees and filling
empty slots with nulls. The \(2n+1\) leaves are called external
elements. Give each such element \(v\) the rank \(\rk(v)\) equal to
its depth in the comparator, where a value leaf uses the corresponding
key and nulls use the filled comparator.

Every consecutive interval of external elements has a unique minimum
rank. The lowest common ancestor of its extremes in the filled
comparator lies between them and is an ancestor of the entire interval.
At each internal Splay vertex take the edge leading to the minimum
in its subtree as heavy. Name each resulting path by its bottom
element. A light edge attaches a path to its \emph{heap-parent}.
Ranks strictly increase from parent to child in this heap of paths.
A rank-\(k\) path has at most \(k+1\) heap-ancestors including itself.
Its heap-descendants form an interval in symmetric order.

Order the heap-children down the path, putting a middle edge after
an outer edge at the same vertex. On either side of the bottom element
this order is monotone in symmetric order. Partition each side into
consecutive \emph{lazy intervals}. Only the first interval on each
side is growing, possibly empty. All others shrink. An interval is
\emph{broken} when a child from the other side intervenes in the full
order. Initially place all children on each side in its growing interval.

For child \(w\) with parent \(v\) put \(d_w=\rk(w)-\rk(v)\). Subtract
zero in a growing interval and the minimum of the \(d\)'s in a shrinking
interval to get the point gap \(y_w\). The root path has point gap zero.
Write
\[
                         f(w)=\ceil{1+\log(1+y_w)}\le G .
\]
In a shrinking interval \(y_w\) is simply the rank minus the minimum
member rank. Transferring the interval intact to a new owner leaves
these differences unchanged. Converting a growing interval to shrinking,
splitting a shrinking interval and deleting from one can only decrease
remaining point gaps. A conversion creates a fresh empty growing
interval on its side.

A pairing of adjacent children on one side makes the higher-rank loser
a new top child of the lower-rank winner on the appropriate side.
It is \emph{internal} if both are in one interval, and \emph{boundary}
otherwise. An internal pairing is \emph{good} when the two contracted
values \(f\) agree. For point gaps \(s>t\) of loser and winner in one
interval the loser moves into a growing interval with point gap \(s-t\).
Its contracted value never rises. If both values were \(k\), then
\(k\ge2\) and \(2^{k-2}\le t<s\le2^{k-1}-1\), so the new value is
at most \(k-1\). Here we used the common offset,
as in~\cite[Lemma 10]{chmel}.

Fix \(\kappa\ge3\) and put \(K=\kappa G\log G\).
Call a boundary pairing \emph{unimportant} if its loser's source
interval is unbroken and has at least \(K\) members, and important
otherwise. Classify by the interval at the start of the splay, before
removing any members. A paid operation is an insertion other than by
internal pairing, or a singleton exchange as described below. We use
the following counts. In \(p\) count only operations after initialization,
with one charge per singleton exchange. The initial heap contributes
\(2n\) separate direct insertions, one for each nonroot path, so
\(I=2n+p\).
\[
\begin{array}{cl@{\qquad}cl}
 a&\text{internal pairings}&g&\text{good internal pairings}\\
 u&\text{unimportant boundary pairings}&p&\text{paid operations}
\end{array}
\]

\begin{lemma}[Simultaneous accounting]\label{lem:transfer}
For this comparison there is a single choice of counts and a legal
ordered trace with \(B=G+1,\ b=3,\ e=1,\ \gamma=1/10\) satisfying
\begin{align}
 S_T(X)&=\Ok(M+a+u+M\log G),                                      \label{eq:h1}\\
 A&=a,\quad I\le2(n+p),\quad V\le17\bigl(g+(p+n)G\bigr),            \label{eq:h2}\\
 p&\le u+\Ok(M\log G),\qquad g\le uG+\Ok(MG\log G),                 \label{eq:h3}\\
 a&\ge \kappa uG\log G/16.                                       \label{eq:h4}
\end{align}
All constants outside the terms marked \(\Ok\) are independent of
\(\kappa\).
\end{lemma}

\subsection{Changes of path and of rank}

We prove Lemma~\ref{lem:transfer} over the next three subsections.
The representation must handle two kinds of events. A comparator
rotation changes ranks while the Splay tree stays fixed. A splay changes
the paths while the comparator stays fixed. Both can change which
child a heavy path follows.

\paragraph{A junction.}
Count a switch when the outgoing heavy child at a vertex \(z\) changes.
A change of minimum deeper in the same child does not by itself
require a switch at \(z\). Process simultaneous switches deepest first.
Then the new child already leads to its final bottom \(v\). Use the
\emph{current} old bottom \(v'\), which may have changed earlier
in this update. Let \(o\) be the bottom under the third child. Both
\(v,o\) hang by light edges at \(z\).

Here is the procedure of~\cite[Section 5.2.4]{chmel} with this order.
Convert the growing intervals of \(v'\) and delete \(v,o\).
If \(v'\) has a heap-parent, isolate \(v'\) in a shrinking singleton
by conversion if needed and at most two splits. Exchange it for \(v\)
on the same incoming light edge. If \(v'\) was the root path, \(v\)
becomes the root path instead. Convert the growing intervals of \(v\).
Insert \(v'\) and \(o\) above its existing children, lower attachment
first, converting after each insertion to leave singletons.
Split the at most two intervals of \(v'\) straddling \(z\) and transfer
the parts above \(z\), along with all higher intervals, to \(v\) in
their old order. The upper part of the path is intact. These transfers
are of shrinking intervals only. This costs at most three paid
operations and constantly many new intervals. The rearranged singletons
have contracted value one. When a switch precedes a rank update, use
differences of member ranks in shrinking intervals. Even a temporary
reversal of parent and child ranks in a singleton has no effect.

\paragraph{A comparator rotation.}
As in~\cite[Lemmas 12--15]{chmel}, promoting \(x\) over \(y\) reduces
by one the ranks on the segment consisting of \(x\) and its outer
subtree. It increases by one the ranks on the analogous segment of
\(y\). The middle and both exterior segments have unchanged ranks.
If the minimum of a Splay subtree changes, uniqueness and integrality
force the old and new minima to lie in the increasing and decreasing
segments respectively, with old ranks differing by one. A subtree
meeting both segments contains \(x,y\). Thus the old minimum is \(y\)
and the new one is \(x\). They lie under different children only at
the lowest common ancestor of their value leaves. There is at most
one switch.

Perform that junction before updating ranks. At each of the at most
four segment borders one of the two neighboring elements is a pivot
or its ancestor, of bounded depth since the rotation is shallow.
An interval with members on both sides of a border has that border
element among its heap-descendants, by consecutiveness. Only constantly
many owners can occur, since in the new path structure they are
heap-ancestors of bounded-rank elements. For each such owner at most
one interval contains the child leading to that element. Convert if
necessary and split the crossing intervals at the borders. Also convert
any nonempty growing interval in a different segment from its owner.
Such an owner is again a heap-ancestor of a border element, since its
descendants span the owner and the interval. There are only two growing
intervals per owner. Now a shrinking interval sees a common rank shift,
and a growing one sees the same shift as its owner. Updating ranks
causes no further change of contracted values. The interval creation
cost per rotation is bounded by an absolute constant.

\subsection{A splay and its two pairing phases}

At a request \(x\) the comparator root is \(x\). The Splay path to the
value leaf of \(x\) is heavy. Denote by \(x^-,x^+\) the minimum-rank
elements in the left and right subtrees of its internal vertex,
allowing nulls. Both ranks are at most 56. The adjacent null on the
left lies one left edge followed by a right run away from the comparator
root. There are at most 54 proper key edges and one last null edge
after the left edge. The right side is symmetric. Each minimum is no
deeper than the corresponding null.

Convert the growing intervals of \(x,x^-,x^+\) and isolate \(x^-,x^+\)
as shrinking singletons on the path of \(x\). Temporarily give these
two elements distinct ranks between zero and one. This changes no heavy
edge before the splay. Their own memberships are singletons and all their
nonempty child intervals are shrinking. Thus we do not alter any stored
value for this convention.

\paragraph{Local structure.}
We recall the rotation analysis of~\cite[Lemmas 16--19]{chmel}.
Group the ancestors of \(x\) in pairs from below, with a possible
single zig at the top. Each ancestor contributes the two light children
beside the search path. A zig-zig therefore hits four consecutive
children on one side. For example let the search go left from \(z\)
to \(y\) and left towards \(x\). Write \(z^+,y^+\) for the minima in
their right subtrees. The four children in top-down order are
\[
                             z^+,\ z,\ y^+,\ y .
\]
The last is skipped in the pairing. After the double rotation the
subtree at the old \(z\) consists of \(y\)'s former right subtree,
the value \(z\), and \(z\)'s former right subtree. The least-ranked
of the first three elements wins that vertex and the other two
become its children. The old \(y\) continues towards \(x^+\).
The opposite zig-zig is the reflection. A zig-zag puts one vertex on
each side continuing towards \(x^-\) and \(x^+\), and a zig does this
on one side. Later steps attach above the resulting pieces. Hence the
remaining children on each side retain their order on a new straight
prefix leading to \(x^-\) or \(x^+\).

For a triple \(t_1,t_2,t_3\) in top-down order the following pairs are
written winner first.
\begin{center}
\begin{tabular}{ccc}
\toprule
Winner & First pair & Second pair\\
\midrule
\(t_1\)&\((t_1,t_2)\)&\((t_1,t_3)\)\\
\(t_2\)&\((t_2,t_3)\)&\((t_2,t_1)\)\\
\(t_3\)&\((t_3,t_2)\)&\((t_3,t_1)\)\\
\bottomrule
\end{tabular}
\end{center}
With an outer winner the middle leaves first, making the extremes
adjacent. The second loser is placed above the first on the same side.
With a middle winner the two losers go to opposite sides, each topmost
on its own side. We need only adjacency at the time of each comparison.
In either phase the pairs are disjoint because different zig-zigs hit
disjoint groups.

For example, start Splay at the descending chain \(3,2,1\) and the
comparator at the ascending chain \(1,2,3\). Promote 3 over 2 in the
comparator and request 1. The right children of the path of 1 are
\(\bot_3,3,\bot_2,2,\bot_1\). The rotation splits the list into
\((\bot_3,3),(\bot_2),(2,\bot_1)\) by rank shifts. The triple
\((\bot_3,3,\bot_2)\) has ranks \((2,1,3)\). The first pair
\((3,\bot_2)\) crosses a boundary and the second \((3,\bot_3)\) is
internal. Thus one cannot infer from an internal second pair that the
first loser belonged to its interval.

Perform the first pairs, then the second pairs. Within each phase do
the internal pairs of each interval in one pass. For a boundary
pair delete the loser from its shrinking interval and insert it into
the winner's appropriate growing interval. These steps are compatible
within a phase since no participant repeats. The remaining intervals
of \(x\), apart from the two isolated children, transfer on their
respective sides to \(x^-,x^+\), above their previous children.
They are shrinking. This realizes the temporary path structure.

Restore the true minima using the junction order above. Any switch
must leave the path towards one of \(x^-,x^+\) on its newly acquired
prefix. Each such old continuing edge is light in the final structure.
On the path to an element of rank at most 56 there are at most 56
light edges, by the strict increase of ranks in the heap. Thus there
are at most 112 switches. Restoring the two ranks causes no additional
rise. At the start their own memberships are shrinking singletons.
Any replacement at one of their attachments is again a singleton.
On their child lists only shrinking intervals are carried over, so the
parent-rank shift cancels. Together with the comparator updates this
proves that the number of junctions and the number of intervals ever
created are \(O(M)\), including the initial intervals. In counting new
intervals we count pieces at a split and reuse an interval when it is
transferred. The potentially numerous boundary moves use existing
growing intervals.

\paragraph{Density and boundary losses.}
Call a splay over an interval one whose requested path owns it just
before the splay. After the first such splay the interval and all its
subsequent pieces are unbroken, as in~\cite[Lemma 20]{chmel}.
Indeed, what remains lies on a straight prefix or is an isolated
singleton. Later insertions and transfers add above the old shrinking
intervals. An exchange keeps the attaching light edge, and a junction
cuts the lists at the switch without changing the order in either
part. No operation inserts an opposite-side child inside an intact
piece.

For an unbroken interval of size \(s\) the number of zig-zigs with
all four hits in it is at least \((s-6)/4\). To see the endpoint
allowance in~\cite[Lemma 21]{chmel}, partition the hits down the
path into the disjoint rotation groups. A group straddling an end of
the interval contributes at most three hits there. A zig or zig-zag
can use at most two at that end. These losses at a given end cannot
both occur. If the initial isolation removes \(x^-\) or \(x^+\), that
member is last on its side and the bottom end cannot also be crossed
by a zig-zig. The isolated member and at most two other hits there still
cost at most three. Thus the estimate holds for the pre-splay size
as well as for the remaining piece. Each complete group gives one
internal pair in each phase. We use no converse about incomplete groups.

Let \(h\) count important boundary pairings. Even for a broken interval
there are at most four boundary losses from it per splay. In the order
on its own side, only the two end groups can meet both it and another
interval, and each group supplies at most two pairs. Charge at most
one broken exposure per interval. Once shrinking, an interval cannot
grow. At sizes at most 12 it loses at most 12 more elements. At an
unbroken exposure of size \(s>12\), at least \((s-6)/2\ge s/4\)
elements leave. Starting below \(K\) there are only
\(O(1+\log K)\) such exposures. This gives
\begin{equation}\label{eq:imp}
             h=\Ok(M\log G),\qquad p\le u+h+O(M).
\end{equation}
The hidden constant can depend on \(\kappa\). Reading the size at
the pairing instead permits one extra exposure crossing the threshold.
Each unimportant loss, on the other hand, belongs to an interval and
splay with at least \((K-6)/2\ge K/4\) internal pairs, since \(K\ge12\).
Those pairs are disjoint across interval--splay choices and at most
four losses charge each choice. This proves~\eqref{eq:h4}.

\paragraph{Bends and value drops.}
A bend is an internal vertex at which consecutive heavy edges change
from left to right or conversely. Let \(Z,W\) count zig-zigs and
zig-zags. Each zig-zag destroys the bend at the lower of its two
ancestors. A zig-zig can create a bend only at the former top of its
winner's path. The straight prefixes can create bends at the two old
tops of the paths of \(x^-,x^+\). A junction can add bends only at
the switch and the old top of the new continuation
\cite[Lemmas 11 and 17]{chmel}. There are at most \(n\) initial bends.
Consequently \(W\le Z+O(M)\). Since \(2Z=a+u+h\) and there is at most
one single zig per request, \(S_T(X)\le 2m+2Z+2W\) proves~\eqref{eq:h1}.

Sum the contracted values of the nonroot paths. Initially the sum
is at most \(2nG\). Each good internal pair lowers it by at least one.
A boundary move replaces a value of at least 1 by one of at most
\(G\), hence increases the sum by at most \(G-1\). A junction places
at most three elements at singleton value one. The other operations
cannot increase the sum. Thus
\[
             g\le 2nG+(u+h)(G-1)+O(M)
                      \le uG+\Ok(MG\log G).
\]
This gives the coefficient one needed in~\eqref{eq:h3}, which a
generic \(O(G)\) insertion estimate alone would not specify.

\subsection{A legal ordered trace}

Represent every interval by a block in top-down order. A growing
block is created by its owner. A shrinking block retains its original
creator even under transfer, since its membership and order do not
change. This distinction lets a pass use the history of its block.
Each path has two standing growing blocks. Begin with arbitrary allowed
values on all \(2n+1\) elements, synchronize them to \(f\), and insert
the initial heap-children bottom first.

For a direct insertion raise the unassigned entrant if necessary to
one above the creator, then insert it and synchronize it to its new
value. The creator is at its ordinary value at most \(G\), so cap
\(G+1\) suffices. For a junction insertion immediately followed by
conversion to a shrinking singleton, keep the legal insertion value
until conversion, then synchronize to one. No comparison intervenes.
This avoids evaluating a growing point gap on an edge whose endpoints
still carry ranks in the old order. For an exchange delete the old singleton, create
a temporary third growing block of that owner, insert the replacement
and convert this block immediately to a shrinking singleton of value
one. The temporary block needs no successor, since the two standing
blocks remain available. All deletions
are from shrinking blocks. Implement each decrease on conversion,
deletion or splitting by unit changes. When a root identity changes,
keep the new root at value one.

Within a phase the internal pairs are disjoint and adjacent. The
smaller point gap wins. For equal contracted values lower that winner
by one before the pass and restore it afterwards. The common value
was at least two. All losers move to the left ends of growing blocks
of their winners on the correct sides. Synchronize them to their new
values. None needs a permanent increase. Complete all temporary
adjustments before the next operation requiring a comparison.

Omit empty matchings. In each of the two phases, an interval has at
most one pass. Follow a piece backwards through its splits, which
preserve the pass count. Along this history there have been at most
two passes in the current splay, including the present one. Thus a
pre-pass count of at least two implies exposure in an earlier splay.
Its surviving pieces are unbroken by the straight-prefix argument
above. For size \(s\ge10\), the complete groups give
at least \((s-6)/4\ge s/10\) pairs per phase. The second phase faces
a list no larger than the first. For \(s<10\) any nonempty pass
suffices. This explains the two exempt prior counts 0 and 1 and gives
\(\gamma=1/10\).

There is one pair in the trace per internal pairing. For the startup
accounting in~\cite[Lemmas 28--30]{chmel} distinguish the \(n\) keys
from the \(N_0=2n+1\) external elements. There are \(N_0-1=2n\)
initial memberships, so \(I=2n+p\). If \(U\) counts unit increases,
initial synchronization costs at most \(N_0G\), each direct insertion
at most \(2G\), and a good pair at most one restoration. All other
adjustments are decreases. The decreases total at most \(U\) plus
the initial sum. Thus
\begin{align*}
 V&\le 2U+N_0(G+1)\\
  &\le 2(N_0G+2GI+g)+N_0(G+1)\\
  &=2g+4pG+(14n+3)G+2n+1\\
  &\le 2g+4pG+17nG .
\end{align*}
This proves~\eqref{eq:h2} and completes the proof of
Lemma~\ref{lem:transfer}.\hfill\(\square\)

\clearpage
\section{Combining the bounds}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The empty word has cost zero and the one-key case costs \(m\).
Otherwise apply Theorem~\ref{thm:comp} to an optimal execution,
so \(M=O(n+\OPT(X))\). By its height bound and the definition of \(G\),
\[
       G\le \ceil{1+\log(2+C_1(1+\ceil{\log(n+1)})^2)}=O(L_2)
\]
for an absolute \(C_1\). The height enters the quantitative comparison
only through this cap.

Apply Lemma~\ref{lem:weak} with \(B=G+1\) to the trace of
Lemma~\ref{lem:transfer}. The stronger Theorem~\ref{thm:pairs} is
optional here since \(\log^2(G+1)=O(G)\). By~\eqref{eq:h2}
and~\eqref{eq:h3},
\begin{align*}
 a&\le C_2\bigl((n+p)G+g\bigr)\\
  &\le C_0 uG+\Ok(MG\log G).
\end{align*}
Crucially, \(b,e,\gamma\) and the constants in~\eqref{eq:h2} were fixed
independently of \(\kappa\). Thus \(C_2\) and \(C_0=2C_2\) can be
fixed first. Now take \(\kappa\ge\max\{16,32C_0\}\) once and for all.
By~\eqref{eq:h4}, \(C_0uG\le16C_0a/(\kappa\log G)\le a/2\).
Absorb to obtain \(a=O(MG\log G)\), and then \(u=O(M)\).
Substitute into~\eqref{eq:h1} and use \(\log G=O(L_3)\).
\end{proof}

The bound retains the startup term inside the product. In the proof,
a remaining factor \(\log G\) already occurs in the count of important
boundary losses in~\eqref{eq:imp}. Sharpening just the insertion term
of the abstract pairing theorem leaves this cost in place.

\bigskip
{\small\noindent\textbf{Contributions and AI assistance.}
Donald D. Poindexter, Jr.\ directed the investigation.
OpenAI Codex and Anthropic Claude assisted with mathematical
development and review. Codex drafted the manuscript. AI-assisted
checks included simulations of the comparator and the interval
operations. The arguments above do not rely on finite tests.
Codex also prepared the January literature update and proof clarifications.
No formal verification of these results is claimed.\par}
\begingroup\small\raggedright

\endgroup
\license
\end{document}